\documentclass[a4paper,10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=33mm,vmargin=27mm]{geometry}
\usepackage{mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\OO}{\mathcal O}
\newcommand{\m}{\mathfrak m}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\length}{\operatorname{length}}
\title{Semilinear rigidity on punctured cuts}
\author{Lucas Duchet-Annez}
\thanks{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}.}
\begin{document}
\begin{abstract}
Let a rank-two bundle on a punctured formal fourfold carry semilinear transport on a doubled coordinate cut. Under a residual weight exclusion and two unscaled cotangent directions, the first cohomology on the reduced cut is a cyclic complete intersection. An explicit trace pairing then kills the normal section boundary, excluding Jordan blocks of size one for the normal coordinate on the fourfold cohomology. We also identify the signed boundary for two orders of restriction and prove a length bound for delayed equations in a split cut. The hypotheses are stated locally, independently of any construction of global arithmetic legs.
\end{abstract}
\maketitle
\tableofcontents

\section{Setup and results}
Let \(k\) be a field of characteristic zero, \(S=k[[x,s,y,v]]\), and \(W=\Spec S\setminus\{\m\}\).
Let \(E\) be a rank-two bundle with a trivialization of its determinant on \(W\). Put \(R=S/(v)\), let \(V\) be its punctured spectrum, and put \(M=H^1(V,E|_V)\) and \(A=H^1(W,E)\). Assume the cohomology modules used below have finite length. For a finite-length module its length is its dimension over \(k\).

The doubled cut is the restriction to \(v^2=0\). Suppose it has an invertible linearized transport for a flat local endomorphism \(\sigma\) of \(S/(v^2)\), restricting to a field endomorphism \(\sigma_0:k\to k\), fixing \(v\), and sending \(y\) to \(\beta y\) for \(\beta\in k^\times\). On the reduced cut, \(\sigma(x)\equiv x\) and \(\sigma(s)\equiv s\) modulo the square of the maximal ideal. In particular \(\sigma\) preserves the origin with invertible cotangent matrix after linearization. We impose the residual exclusion
\begin{equation}\label{weights}
 \sigma_0(\lambda)/\lambda \ne \beta^j
 \qquad(\lambda\in k^\times,\ j\in\mathbb Z\setminus\{0\}).
\end{equation}
This is an assertion about the chosen field, not a condition invariant under arbitrary extensions of it. For example, identity coefficient action and \(\beta=2\) satisfy it. The statements make no assertion that a particular arithmetic transport or the exclusion persists after scalar extension.

\begin{theorem}\label{main}
If \(M\ne0\), it is isomorphic as an \(R\)-module to \(R/(y^m,f,g)\), where \(m\ge1\) and \((f,g)\) is a parameter pair modulo \(y\). With this notation the connecting map on sections for the doubled cut
\[
  \Gamma(V,E|_V)\longrightarrow H^1(V,E|_V)
\]
is zero. Equivalently \(A[v]\subset vA\), so multiplication by \(v\) has no Jordan block of size one. In particular
\(\length(A/v^2A)=2\length(A/vA)\).
\end{theorem}

The cut argument separates into a semilinear relation count and a normal trace identity. The relation count is specific to the codimension and to \eqref{weights}. The trace identity does not require semilinear data or cyclicity of \(A\). Neither result implies simultaneous transport for two different arithmetic legs.

For context, the use of free presentations and duality for bundles on punctured spectra is classical; see Horrocks \cite{Horrocks}. Taking traces of Atiyah classes is also classical; see \cite{BF}. The specific issue here is vanishing of the first normal section boundary after imposing \eqref{weights}, using a parameter-row formula for the trace. In the two-leg setting, the relation between the two orders of restriction, rather than either restriction separately, is important. Sections~\ref{twocut} and~\ref{delayed} give the corresponding algebraic statements with their assumptions explicit.

\section{The relation budget and semilinear weights}
\begin{lemma}\label{budget}
If \(e=\dim_k M/\m M\), then \(\dim_k\Tor^R_1(M,k)\le e+2\).
\end{lemma}
\begin{proof}
Use a minimal generating set of \(M\) to form an extension of \(\OO_V^e\) by \(E|_V\). Its boundary surjects onto \(M\); consequently the middle bundle has zero first cohomology, since \(H^1(V,\OO_V)=0\). Its reflexive section module over the regular local threefold \(R\) has depth three: depth at least two by reflexivity, and the next local cohomology vanishes by the preceding calculation. It is free by Auslander--Buchsbaum. Global sections of the extension present \(M\) as a quotient of \(R^e\) by the image of \(R^{e+2}\).
\end{proof}

\begin{lemma}\label{modules}
Let \(M\ne0\) be a finite-length \(R\)-module with invertible linearized semilinear transport for \(\sigma\) and satisfying the bound of Lemma~\ref{budget}. Under \eqref{weights}, \(M=R/(y^m,f,g)\) up to choice of a generator, with \((f,g)\) a parameter pair modulo \(y\).
\end{lemma}
\begin{proof}
Write \(R_0=R/(y)\), \(Q=M/yM\), \(K=M[y]\), and \(b=\dim_k\soc Q\). Use \(L[j]\) for residual transport on \(L\) multiplied by \(\beta^j\). Work with the category of finite-dimensional spaces with invertible linearized \(\sigma_0\)-transport. Flatness of field extension gives kernels and cokernels, and finite dimension gives finite length. No nontrivial twist of a simple factor is isomorphic to that factor: taking determinants of a hypothetical isomorphism gives a coboundary \(\beta^{j\dim L}\), contradicting \eqref{weights}. In each twist orbit of simples choose an indexing by \(\mathbb Z\). For finite-length modules over \(R\) the residual factors are those from any stable filtration with pieces killed by \(\m\). They can be used without a splitting of the transport.

The change-of-rings spectral sequence \cite{Stacks} for reduction modulo \(y\) gives
\[
 \Tor^{R_0}_2(Q,k)\longrightarrow (K/\m K)[1]
 \longrightarrow \Tor^R_1(M,k)
 \longrightarrow \Tor^{R_0}_1(Q,k)\longrightarrow 0.
\]
Indeed \(R_0\otimes_R^{\mathbf L}M\) has homology \(Q,K[1]\) in homological degrees zero and one, where the normal Koszul generator mapping to \(y\) has twist one. The edge sequence then follows by further derived tensor product with \(k\). The first term is \(\soc Q\) with no cotangent twist. The last has dimension \(e+b\), by the Betti number Euler characteristic over the regular surface \(R_0\).

Choose one twist orbit occurring in \(Q\), and take its largest index \(j\) in \(M\). The exact sequence \(0\to K[1]\to M[1]\xrightarrow{y}M\to Q\to0\) puts a factor of index \(j\) in \(K\). It already occurs in \(K/\m K\), because the successive radical layers of \(K\) are quotients of sums of its top: multiplication by the cotangent directions \(x,s\) introduces no twist. Thus \((K/\m K)[1]\) has a factor not in the first term of the edge sequence. The relation bound implies \(e+b+1\le e+2\), so \(b=1\).

Write \(\chi\) for the socle character of \(Q\). Successive socle layers of \(Q\) embed in sums of its socle by the corresponding monomial multiplications, equivariantly since \(x,s\) are unscaled on cotangents. Every factor of \(Q\) is therefore \(\chi\). The layers for the \(y\)-adic filtration of \(M\) are quotients of \(Q[j]\), \(j\ge0\). Thus every factor of \(K[1]\) has strictly positive twist relative to \(\chi\), and the first arrow in the edge sequence vanishes. It follows that \(K/\m K\) has dimension one. As before all factors of \(K\) have a single twist. The last nonzero layer \(y^{m-1}M\) lies in \(K\) and determines that twist, so \(K\) is contained in the last layer (the two layers of the induced filtration with different indices could not share a factor).

Multiplication by \(y\) between successive layers is injective until the last: if a class in the \(j\)-th layer maps to zero, correct its representative by an element of \(y^{j+1}M\) so it is killed by \(y\), and use \(K=y^{m-1}M\). The layer maps are already surjective. Thus \(Q\), up to a twist, is isomorphic to \(K\), and comparison of tops gives \(e=1\). These same isomorphisms make \(M\) free over \(k[y]/(y^m)\). The cyclic \(Q\) is a surface quotient with simple socle; its defining ideal has two minimal generators by the surface Betti count. Lift them to \(f,g\) in the defining ideal of \(M\). The regular sequence \(f,g,y\) shows that the quotient by \(f,g,y^m\) has length \(m\length Q\), the same as \(M\). The surjection to \(M\) is therefore an isomorphism.
\end{proof}

\begin{remark}[Why the twist exclusion matters]
If \(\beta^m=\sigma_0(b)/b\) for \(m\ge1\) and \(b\in k^\times\), take the allowed substitution fixing \(x,s\) and let \(z=y^m/b\), which is fixed. The cokernel of
\[
       \begin{pmatrix}x&s&z&0\\0&x&s&z\end{pmatrix}
\]
has invertible linearized transport, since the entries are invariant. Its maximal minors generate \((x,s,z)^2\); it is finite length, nonzero, and has two generators and four relations. Thus the relation budget alone does not force cyclicity.
\end{remark}

\section{The normal boundary and a trace formula}
If \(M\) is cyclic the extension in Lemma~\ref{budget} for a generator identifies \(E_0=E|_V\) with \(\ker(r:\OO_V^3\to\OO_V)\), with \(r=(y^m,f,g)\); a parameter row gives a surjection on the puncture. For a general parameter row \(r=(r_1,r_2,r_3)\), put \(J=(r_1,r_2,r_3)\). In the following proposition only this description of \(E_0\) is assumed. The connecting homomorphism
\(\delta:\Gamma(V,E_0)\to R/J\) is defined by the exact sequence restricting \(E\) from \(v^2=0\) to \(v=0\). Let \(e_i\) be the standard coordinate vectors and set \(\theta_i=\delta(r^t\times e_i)\), using the alternating cross product in three dimensions.

\begin{proposition}\label{jac}
For every continuous \(k\)-linear coordinate derivation \(D\) of \(R\),
\[
                 \sum_i (D r_i)\theta_i=0\quad\text{in }R/J.
\]
\end{proposition}
\begin{proof}
Extend \(D\) to \(S\) holding \(v\) fixed. For a derivation \(d\) choose, in local volume frames on \(W\), operators on \(E\) differentiating frame coordinates with symbol \(d\). Their differences are trace-free endomorphism cocycles \(P_d\) (the determinant transitions are one). Thus \(\tr(P_{\partial_v}\smile P_D)=0\) in \(H^2(W,\OO_W)=0\). Restricting the two cocycles and a coboundary representative for this equality to \(V\) gives the same vanishing there. Only the endomorphism cocycle, not a normal derivation of the quotient ring, is being restricted.

Let \(T=P_{\partial_v}|_V\). Its action on a section represents the normal boundary, up to a single overall sign: locally lift the section and correct the lift modulo \(v^2\) by subtracting \(v\) times its frame derivative. The differences divided by \(v\) are precisely the endomorphism discrepancies acting on the section. On \(D(r_i)\) put \(t_i=e_i/r_i\) and \(\epsilon_{ij}=t_j-t_i\). Then \(\epsilon\) represents \(1\) in \(R/J\) under the kernel sequence. For the tangential derivation on the kernel use operators \(s\mapsto Ds+t_i(Dr)s\); subtracting these yields \(\epsilon_{ij}\otimes (Dr)|_{E_0}\).

Give the kernel its area form \(\omega(b,c)=\det(t_i,b,c)\), independent of \(i\). With \(s_D=r^t\times(Dr)^t\), the functional \(Dr\) on the kernel is \(-\omega(s_D,-)\). Hence
\[
 \tr\!\left(T_{ij}(\epsilon_{jk}\otimes Dr)\right)
      =(Dr)T_{ij}\epsilon_{jk}=\omega(T_{ij}s_D,\epsilon_{jk}).
\]
Here trace zero on a two-dimensional space says \(T_{ij}\) is skew for the area form. The last cup product is \(\bigl(\sum_i(Dr_i)\theta_i\bigr)\omega(\epsilon\smile\epsilon)\), up to sign. On triple intersections \(\omega(\epsilon_{12},\epsilon_{23})=1/(r_1r_2r_3)\). The annihilator of this class in \(H^2(V,\OO_V)\) is \(J\): in the direct limit over common denominators, the colon of \((r_1^{n+1},r_2^{n+1},r_3^{n+1})\) by \((r_1r_2r_3)^n\) is \(J\) by regularity of all permutations of the powered parameter sequence. The trace vanishing therefore proves the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Lemmas~\ref{budget} and~\ref{modules} give the stated reduced form. The comparison of kernel bundles lifts to \(cH\) on the ambient free triple, with \(rH=\sigma r\) and \(c\) a unit. One way to obtain the lift is to compare the extensions of the trivial line by the kernels: the chosen generator of first cohomology is carried to a unit multiple, which gives the comparison of extensions. The lifted map and its inverse extend in the free triples across the puncture by depth. In the Koszul generators the induced map has matrix \(c\det(H)H^{-t}\), by the cross product formula. Since \(\sigma v=v\), naturality of the normal connecting map gives
\[
                         H\,\sigma\theta=\det(H)\theta
                         \qquad\text{in }(R/J)^3.
\]
The first column of \(H\) is \(\beta^m e_1\) modulo \(J\): compare with the evident lift of \(\sigma(y^m)\); their difference is a Koszul syzygy. Modulo the maximal ideal the lower block of \(H\) induces the transport of the two minimal generators of the surface parameter ideal. Its simple factors are trivial, by the monomial filtration and the unscaled cotangents. The determinant therefore has residual weight \(m\). The \(y\)-layers in the ring with its substitution have weights \(0,\ldots,m-1\); within each layer, the surface radical filtration has trivial factors before twisting.

The lower two components of the displayed equality cannot be nonzero: after twisting the right side to the left, its lower-block equation would force a common simple factor between the weights \(0,\ldots,m-1\) and weight \(m\). Equivalently, take the first nonzero \(y\)-layer and use the surface radical filtration in that layer. In the first component the required weight is zero. Thus \(\theta=(\theta_1,0,0)^t\), and if \(\theta_1\ne0\) it survives modulo \(y\) and \(y^{m-1}\theta_1\ne0\) by freeness over \(k[y]/y^m\).

Apply Proposition~\ref{jac} with \(D=\partial_y\), to obtain \(m y^{m-1}\theta_1=0\). This forces \(\theta_1=0\) in characteristic zero. The Koszul sections generate global sections of the kernel, since a parameter triple is a regular sequence and the free sections across the puncture extend. Hence \(\delta=0\). The boundary for multiplication by \(v\) on the full fourfold surjects onto \(A[v]\); natural reduction to the doubled cut identifies the image of \(\delta\) with the image of \(A[v]\) in \(A/vA\), injected into \(M\). This gives \(A[v]\subset vA\). A nilpotent operator has this property precisely when its Jordan blocks all have size at least two, and the formula for lengths follows block by block.
\end{proof}

\begin{remark}[The trace identity does not by itself kill the boundary]
Over \(k[[v,x,y,z]]\), take the volume monad with row
\((v,x,y,z)\) and column \((x,-v,z,-y)^t\).
On \(v=0\) the middle cohomology on the puncture identifies with the kernel of \(r=(x^2,y,z)\) by
\[
 (s_1,s_2,s_3,s_4)\longmapsto
 (s_2,xs_3-zs_1,xs_4+ys_1).
\]
The column maps to zero, and this induces an isomorphism by solving for the source on \(D(x),D(y),D(z)\). In the reduced monad the first ambient coordinate section maps to \(-r^t\times e_1\). Its local lift to the double is obtained by subtracting \(v\) times a local splitting of the row \((x,y,z)\) on the last three coordinates. Under the displayed identification the differences of these splittings become differences of local preimages of \(x\) under \(r\). Thus the first boundary value is \(\pm x\) in \(k[[x,y,z]]/(x^2,y,z)\). The other two Koszul sections lift via vectors \((0,-z,0,x)\) and \((0,y,-x,0)\), up to signs. The boundary is nonzero, but \(x\) annihilates the corresponding Jacobian column in the quotient. This example has no assumed semilinear transport satisfying the hypotheses of Theorem~\ref{main}.
\end{remark}

\section{Two orders of cutting}\label{twocut}
Suppose \(H^2(W,E)\) is identified by the volume residue pairing with the finite \(k\)-dual \(A^\vee\). For \(a=v^i\), \(b=s^j\) with \(i,j\ge1\), put \(M_a=H^1(W\cap V(a),E|_{V(a)})\), and similarly for \(b\). Let \(C=A/(a,b)A\).
\begin{proposition}\label{boundary}
There are natural maps \(\Delta_{ab},\Delta_{ba}:C^\vee\to C\), with \(\Delta_{ba}=-\Delta_{ab}\), and
\[
       \length(M_a/bM_a)=2\length(C)-\operatorname{rank}\Delta_{ab}
                         =\length(M_b/aM_b).
\]
The two middle quotients both inject into the first cohomology on the twice restricted puncture. They contain the same restriction image of \(C/\operatorname{im}\Delta_{ab}\). This does not identify their full images.
\end{proposition}
\begin{proof}
Use the snake lemma on multiplication by \(b\) in \(0\to A/aA\to M_a\to A^\vee[a]\to0\).
The right kernel is \(C^\vee\), and the left cokernel is \(C\).
On an affine Čech complex represent \(n\in C^\vee\) by \(\eta\) and choose \(d\alpha=a\eta,\ d\beta=b\eta\). The snake maps \(n\) to \([b\alpha-a\beta]\) modulo \((a,b)A\). The expression is closed; changing primitives adds multiples of \(a,b\) and changing \(\eta\) by a boundary adds cancelling terms. Interchanging \(a,b\) negates it. The last cokernel \(A^\vee[a]/bA^\vee[a]\) has dimension \(\dim C\) by rank-nullity (it need not be canonically \(C^\vee\)). This gives the length formula. The injections and the claim about the common image follow from the multiplication sequences and functoriality of restriction.
\end{proof}

\begin{proposition}[Uniform normal blocks]\label{uniform}
Suppose \(t=\dim A/\m A>1\), \(\dim \Tor^S_1(A,k)\le2t+2\), and \(A/vA\) has simple socle. If all \(v\)-blocks on \(A\) have the same size, then \(A^\vee\) is cyclic as an \(S\)-module, and its defining quotient algebra has embedding dimension four.
\end{proposition}
\begin{proof}
Multiplication by the penultimate power of \(v\) identifies \(A/vA\) with \(A[v]\). Since the socle of \(A\) is contained in \(A[v]\), it is simple. Thus \(A^\vee\cong B=S/I\) for some ideal \(I\), and \(\dim \soc B=t\). If its embedding dimension is at most three, a regular parameter in \(I\) can be eliminated, leaving a regular threefold. Writing \(p\) for the number of minimal generators of the defining ideal there, its Betti vector is \((1,p,p+t-1,t)\) by the rank sum and top Koszul homology. We have \(p\ge4\), since a three-generator parameter ideal would have Gorenstein quotient. Over \(S\) the extra zero coordinate multiplies the Betti polynomial by \(1+z\). Koszul duality for the finite \(k\)-dual then gives \(\dim\Tor_1^S(A,k)=\dim\Tor_3^S(B,k)=p+2t-1>2t+2\), a contradiction.
\end{proof}

\section{A length estimate for split equations}\label{delayed}
The following numerical statement isolates the algebra after an arithmetic or geometric comparison has supplied annihilator conditions. It does not claim that those conditions follow from a finite test.

\begin{proposition}\label{norm}
Let \(f,h\in k[[a]][s]\), with \(f\) monic in \(s\) of degree \(e\ge2\) and \(f(0,s)=s^e\). Suppose the ideal \((f,a^d h)\) has finite colength \(n\), with \(d\ge2\). Assume \(s^2\partial_s\) preserves this ideal and \(h(0,s)=c s^{e-1}\pmod{s^e}\) for \(c\ne0\). Then \(n\ge de+e\). If, in addition, the coefficient of \(a\) in the reduced representative of \(h\) modulo \(f\) has \(s\)-order at least \(e-2\), then
\[
                              n\ge de+2e-2 .
\]
\end{proposition}
\begin{proof}
Let \(B=k[[a]][s]/(f)\); it is free of rank \(e\) over \(k[[a]]\). Finite colength gives injectivity of multiplication by \(h\), and \(n=de+\operatorname{ord}_a\det(m_h)\). Replace \(h\) by its representative of degree less than \(e\). Write \(f=s^e+aP(s)\pmod{a^2}\). Stability, with \(d\ge2\), gives \(s^2P'-esP\equiv0\bmod s^e\) by subtracting \(esf\) from \(s^2\partial_s f\). Hence \(P\) is a multiple of \(s^{e-1}\). In the matrix of \(m_h\) the columns indexed by \(s,\ldots,s^{e-1}\) are divisible by \(a\). Divide each by \(a\). Reducing modulo \(a\), their terms from reducing \(c s^{e-1+i}\) have the shape \(-c P s^{i-1}\), \(i\ge1\). The other terms are \(s^i\) times the order-one coefficient of \(h\), reduced modulo \(s^e\). These columns and the first column are therefore all in \((s)\) modulo \(a\), giving one further power of \(a\) in the determinant. Under the additional assumption these divided columns are all in \(k s^{e-1}\) modulo \(a\), spanned by the first column. Subtract suitable multiples of the first column and divide each of the other \(e-1\) columns by \(a\) once more. This gives the second bound.
\end{proof}

For the first bound the binary data \(f=s^e,\ h=s^{e-1}+a\) attain equality and satisfy the stated stability condition. They do not assert realization by a bundle with two intrinsic comparisons. In a split kernel triple \((b^m,f,a^d h)\), the two elementary splittings over \(D(b),D(f)\) give the first nonzero term
\[
              \pm [h(0,s)/(b^m s^e)]E_{12}
\]
in its Čech transition at degree \(d\). The annihilator test by the row parameter \(s\) is exactly the first congruence on \(h\), by the parameter-sequence colon computation. At the next order write \(P=p s^{e-1}\) and \(h=c s^{e-1}+aH_1\) modulo \(a^2\); the new numerator over \(b^m s^e\) is \(H_1-cp s^{e-2}\). Annihilation by \(s^2\) gives the additional condition of Proposition~\ref{norm}. Proving this extra annihilation for an actual comparison is a separate arithmetic step; it is not assumed to be automatic from first-order annihilation.

\section{Limitations}
These results address a formal local model. They neither prove simultaneous transport at two primes nor classify all possible fourfold defects. In particular they do not prove a global minimum for defect length, or the existence or maximality of any signed open in an arithmetic construction. The two-cut boundary and the delayed length estimate are tools for such a classification, not substitutes for the missing comparison on the common jet.

\medskip
\noindent\textit{Provenance.} This private synthesis was prepared with AI assistance for mathematical checking, prior-art screening, and drafting. It reorganizes arguments from the project notes on cut cyclicity, normal trace, common boundaries, and delayed first classes. No numerical experiment is used as proof. Human review is pending.

\end{document}